\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The maximum error of a truncated Niagara rule table}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}

\newcommand{\norm}[1]{\|#1\|}
\newcommand{\one}{\mathbf 1}
\newcommand{\file}[1]{\texttt{#1}}

\title[Truncated Niagara tables]{The maximum error of a truncated Niagara rule table}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
A network switch can divide traffic among $k$ servers with a table of prefix rules, but there is room for only a few
rules. The algorithm Niagara of Kang et al.\ computes an exact table, and the simplest way to save rules is to keep only
its first $n$ rules. Sadeh, Rottenstreich and Kaplan proved that this is optimal for the sum of the deviations of all servers.
For the largest deviation of a single server they conjectured in 2021 that it stays below the next power of two above the
smallest value that $n$ rules allow, so that less than a factor of two is lost. Blake Stone published a proof of this conjecture
on 23 December 2026. We give two proofs, which were found independently of it. The conjecture means that for
every power of two $t$ Niagara needs the smallest possible number of rules to bring all deviations below $t$. Our first proof is an
induction over the powers of two, from large to small, and does not use earlier theorems on Niagara. It compares all ways of rounding the loads to multiples of $t$: a
rounding that rounds up $r$ more of the servers with the largest remainders than Niagara does needs at least $r$ more rules.
By an example of the same authors the factor two cannot be improved. We also derive the conjecture from their theorem on the
sum of the deviations, and ask for the best factor for a given number of servers.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Splitting traffic with prefix rules}

A switch in a computer network has to divide its traffic among $k$ servers, say in the proportion $7:6:3$. One way to do
this is a table of rules. The switch reads $W$ bits of every packet, the \emph{address}, and we assume that all $N=2^W$
addresses occur equally often. A \emph{rule} consists of a prefix, which is a string of at most $W$ bits, and a server. A
packet goes to the server whose rule has the longest prefix with which its address begins. Such tables are kept in a
special memory, called TCAM, which compares an address with all rules at once. This memory needs much power and serves
other tasks as well, so there is room for only a few rules.

Let $p_i$ be the number of addresses that server $i$ should get. The \emph{target} $p=(p_1,\dots,p_k)$ is a vector of
nonnegative integers with sum $N$. There is always a table that gives every server exactly its share, but it may need up
to $Wk$ rules \cite[Section V]{SRK23}. With fewer rules one has to accept errors.

\subsection{An example}\label{sec:example}

Let $W=4$ and $p=(7,6,3)$. Table~\ref{tab:example} shows how the algorithm Niagara of Kang, Ghobadi, Reumann, Shraer and
Rexford \cite{KGRSR} builds a table for this target. The first rule has the empty prefix and gives all $16$ addresses to
server~$1$, which has the largest share. Now server~$1$ has $9$ addresses too many, server~$2$ has $6$ too few and
server~$3$ has $3$ too few. The second rule, with the prefix $0$, takes $8$ addresses from the server with the largest
surplus and gives them to the server with the largest deficit. This goes on until every server has its share.

\begin{table}[ht]
\centering
\begin{tabular}{cccccc}
\toprule
rule & prefix & server & servers of the addresses $0000$ to $1111$ & deviations & maximum error\\
\midrule
1 & \texttt{****} & 1 & \texttt{1111 1111 1111 1111} & $(-9,6,3)$ & 9\\
2 & \texttt{0***} & 2 & \texttt{2222 2222 1111 1111} & $(-1,-2,3)$ & 3\\
3 & \texttt{000*} & 3 & \texttt{3322 2222 1111 1111} & $(-1,0,1)$ & 1\\
4 & \texttt{1000} & 3 & \texttt{3322 2222 3111 1111} & $(0,0,0)$ & 0\\
\bottomrule
\end{tabular}
\caption{Niagara for $W=4$ and $p=(7,6,3)$. Each line shows the state after the rules up to this line. Prefixes are filled
up with stars. The deviation of a server is its share minus the number of addresses that it has.}
\label{tab:example}
\end{table}

If there is room for only three rules, one can simply leave out the last one. Then server~$1$ has one address too many and
server~$3$ has one too few, and no other table with three rules is better. In general something is lost. An example from
\cite[Section II]{SRK22} is $W=3$ and $p=(4,1,1,1,1)$. The first two rules of Niagara give $4$ addresses each to the servers
$1$ and $2$, so that server~$2$ has $3$ addresses too many. A table with the loads $(6,2,0,0,0)$ also needs only two rules,
and there no server is off by more than $2$. The question of this paper is how much can be lost in this way.

\subsection{Tables, sequences and Niagara}\label{sec:definitions}

A \emph{table} is a finite set of rules with different prefixes. One of the rules has the empty prefix, so that every
address has a server. The \emph{load} $q_i$ of server $i$ is the number of addresses that go to it, and its
\emph{deviation} is $d_i=p_i-q_i$. The deviations add up to $0$. The \emph{maximum error} is $\norm d=\max_i|d_i|$, and the
\emph{total deviation} is $\sum_i|d_i|$.

Suppose that we add the rules of a table in the order of increasing length of their prefixes. The first rule gives all
addresses to one server. When a rule with a prefix of length $\ell$ is added, the $2^{W-\ell}$ addresses that begin with this
prefix have all belonged to the same server so far, and now they go to the server of the new rule. This leads to the
following notion \cite{SRBKK}. A \emph{sequence of $n$ rules} consists of a first rule, which gives all $N$ addresses to one
server, and of $n-1$ \emph{moves}. A move takes $2^x$ addresses from one server and gives them to another one, where $x$ is an
integer with $0\le x\le W$, and $2^x$ is its \emph{size}. We only count: a sequence does not say which addresses are moved, and
we even allow that a load becomes negative. So every table with $n$ rules has the loads of a sequence of at most $n$ rules.

\emph{Niagara} computes a sequence for a given target. The first rule gives all addresses to a server with the largest
$p_i$. As long as the deviations are not all $0$, the algorithm then takes a server $i$ with the largest deviation
$d_i=a>0$ and a server $j$ with the smallest deviation $d_j=-b<0$, and moves $2^x$ addresses from $j$ to $i$, where $x$ is
the largest integer that minimizes
\begin{equation}\label{eq:choice}
  |a-2^x|+|b-2^x| .
\end{equation}
Between servers with equal deviations any choice is allowed. It has no influence on the numbers that occur as deviations
after each step. The sizes of the moves never increase \cite[Section 4.1]{KGRSR}, and the first $n$ rules do come from a
table with at most $n$ rules \cite[Property 1]{SRK23}: before a move of size $2^x$ no prefix is longer than $W-x$, and
server $j$, which has a positive load, has a whole block of $2^x$ addresses with a common prefix. (If there are fewer than $n$
rules, we take all of them.)

\subsection{The question}

For a target $p$ and a number $n\ge1$ let $E_n$ be the smallest maximum error of a table with at most $n$ rules, and let
$G_n$ be the maximum error of the first $n$ rules of Niagara. Kang et al.\ already proposed to keep only the rules with
the shortest prefixes when the memory is too small \cite[Section 4.2]{KGRSR}. Sadeh, Rottenstreich, Barkan, Kanizo and
Kaplan \cite{SRBKK} proved that the complete sequence of Niagara is as short as possible, so that $E_n=0$ implies $G_n=0$,
and asked whether the first rules of such a sequence always give a good approximation in some norm. Sadeh, Rottenstreich
and Kaplan \cite{SRK20,SRK22} found efficient algorithms for a table with at most $n$ rules and the smallest maximum error.
They compared it with the first $n$ rules of Niagara. For random targets the difference is tiny. For the target
$(2^{h+1},1,\dots,1)$ with $2^{h+1}+1$ servers, however, they found $G_2/E_2=2-2^{-h}$. The example above is the case $h=1$.
They stated the following conjecture, in Section XIII-E of the preprint.

\begin{conjecture}[Sadeh, Rottenstreich and Kaplan {\cite[Conjecture 1]{SRK22}}]\label{conj:SRK}
Let $P$ be a partition and let $P'$ be its optimal approximation in $L_\infty$, with $n$ TCAM rules. Choose $h$ such that
$2^h\le|P-P'|_\infty<2^{h+1}$. Then truncating a Niagara TCAM to $n$ rules induces a partition $P''$ such that
$|P-P''|_\infty<2^{h+1}$.
\end{conjecture}

Here a partition is a vector of $k$ nonnegative integers with sum $2^W$, that is, a target or the loads of a table, and
$|\cdot|_\infty$ is the maximum error. So the conjecture says that $2^h\le E_n<2^{h+1}$ implies $G_n<2^{h+1}$.

For the total deviation the same authors proved that the first $n$ rules of Niagara are optimal
\cite{SRKi,SRK23}, see Theorem~\ref{thm:total} below. They remarked that a table which is optimal for one of the two
measures is optimal for the other one up to the factor $k$, that much more seems to be true, and asked how similar the two
measures really are \cite[Sections V and VII]{SRK23}.

\subsection{An earlier proof}

The conjecture was first proved by Stone \cite{Stone}, whose paper was put on GitHub on 23 December 2026. The first version of
the present paper was made public on 25 December 2026, without knowledge of it. Stone shows the conjecture, and also that the
first rules of Niagara reach a maximum error below a power of two as early as possible. The proof there starts from the theorem on the
total deviation, as our second proof does. Our first proof does not need this theorem.

\subsection{The result}

\begin{theorem}\label{thm:main}
Let $p$ be a target, and let $m\ge0$ and $n\ge1$ be integers. If some sequence of at most $n$ rules has maximum error less
than $2^m$, then the first $n$ rules of Niagara have maximum error less than $2^m$.
\end{theorem}

So for every power of two $t$ Niagara needs the smallest possible number of rules to bring the maximum error below $t$,
and it does this for all $t$ in the same run. For $t=1$ this is the theorem of \cite{SRBKK} mentioned above.

\begin{corollary}\label{cor:conj}
Conjecture~\ref{conj:SRK} is true. If $E_n=0$, then $G_n=0$. If $2^h\le E_n<2^{h+1}$, then
\[
  G_n\le2^{h+1}-1\le(2-2^{-h})\,E_n<2E_n .
\]
\end{corollary}

\begin{proof}
Every table with at most $n$ rules has the loads of a sequence of at most $n$ rules. So we can apply the theorem with $m=0$
if $E_n=0$, and with $m=h+1$ if $2^h\le E_n<2^{h+1}$. All deviations are integers. Hence $G_n<2^{h+1}$ means
$G_n\le2^{h+1}-1$, and this is $(2-2^{-h})2^h\le(2-2^{-h})E_n$.
\end{proof}

The example of \cite{SRK22} has $E_2=2^h$ and $G_2=2^{h+1}-1$, see Section~\ref{sec:sharp}. So for every $h$ both bounds
are attained, and the factor two cannot be improved.

\subsection{The idea of the proof}

Let $t$ be a power of two. A sequence with maximum error less than $t$ can be changed into one with the same property and
not more rules in which all moves have size at least $t$ (Lemma~\ref{lem:rounding}). Then all loads are multiples of $t$,
and every $p_i/t$ is rounded up or down to a neighboring integer. So we have to compare the numbers of rules that the
different ways of rounding need. Niagara finds one of them, and we prove by induction, from $t=N$ down to $t=1$, that no
other one needs fewer rules. For the induction one also has to know how much more the others cost. Let $H$ consist of the
servers with the largest remainders of $p_i$ modulo $t$. If a rounding rounds up $r$ more servers of $H$ than Niagara does,
then it needs at least $r$ more rules (Proposition~\ref{prop:main}). This proof is in Sections~\ref{sec:facts}
to~\ref{sec:induction} and uses nothing from the literature. Section~\ref{sec:second} contains a shorter one that uses the
theorem on the total deviation.

\section{Simple facts on Niagara}\label{sec:facts}

In this lemma the deviations may be any real numbers with sum $0$, and $x$ may be any integer. We shall need this in
Section~\ref{sec:second}.

\begin{lemma}\label{lem:step}
Suppose that at some moment the largest deviation is $a>0$, the smallest one is $-b<0$, and Niagara makes a move of size
$2^x$. Put $\alpha=\min(a,b)$ and $\beta=\max(a,b)=\norm d$.
\begin{enumerate}
\item[(a)] If the interval $[\alpha,\beta]$ contains a power of two, then $2^x$ is the largest one in it. Otherwise there
is an integer $y$ with $2^y<\alpha\le\beta<2^{y+1}$. In this case $2^x=2^{y+1}$ if $a+b\ge3\cdot2^y$, and $2^x=2^y$ if
$a+b<3\cdot2^y$.
\item[(b)] The two new deviations have absolute values less than $\beta$. So the maximum error never increases.
\item[(c)] If $\norm d\ge2^m$, then $2^x\ge2^m$.
\item[(d)] The total deviation becomes smaller. So Niagara stops if the target consists of integers.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function $s\mapsto|a-s|+|b-s|$ is constant on $[\alpha,\beta]$, strictly decreasing to the left of this interval
and strictly increasing to the right of it. This proves the first statement. In the second case only $2^y$ and $2^{y+1}$
can be minimizers. The two values are $a+b-2^{y+1}$ and $2^{y+2}-(a+b)$, and the second one is not larger than the first
one if and only if $a+b\ge3\cdot2^y$.

(b), (d) The new deviations are $a-2^x$ and $2^x-b$. In the first case of (a) both have absolute value at most
$\beta-\alpha$, and the sum of the two absolute values falls from $\alpha+\beta$ to $\beta-\alpha$. In the second case
$a$ and $b$ lie between $2^y$ and $2^{y+1}$. So both new absolute values are less than $2^y$, and both old ones are greater.

(c) In the first case $2^x$ is the largest power of two that is at most $\beta$, and $2^m$ is such a power. In the second
case $2^m\le\beta<2^{y+1}$ gives $2^m\le2^y\le2^x$.
\end{proof}

After the first rule all deviations lie between $-N$ and $N$, and by (b) this remains so. For a target of integers we have
$a,b\ge1$, and (a) shows that $1\le2^x\le N$, as we required for a move.

\section{Large moves are enough}\label{sec:rounding}

Let $t=2^m\le N$. We write
\begin{equation}\label{eq:level}
  p_i=t(u_i+f_i)\quad\text{with an integer $u_i$ and }0\le f_i<1,\qquad F=\sum_if_i,\qquad A=\{i:f_i>0\}.
\end{equation}
The number $F$ is an integer, because $N$ is a multiple of $t$. We say that these are the numbers of \emph{level} $m$ and
write $F_m$ and $A_m$ if the level is not clear. Let $u=(u_1,\dots,u_k)$. For a set $S$ of servers let $\one_S$ be the vector
with entries $1$ for $i\in S$ and $0$ for the other $i$.

Suppose that all loads $q_i$ are multiples of $t$. The inequality $|p_i-q_i|<t$ means that the integer $q_i/t$ lies
strictly between $u_i+f_i-1$ and $u_i+f_i+1$. So it is $u_i$ or $u_i+1$ if $f_i>0$, and $u_i$ if $f_i=0$. Since the loads
add up to $N$, the maximum error is less than $t$ if and only if
\begin{equation}\label{eq:rounded}
  q=t(u+\one_S)\qquad\text{for a set }S\subseteq A\text{ with }|S|=F .
\end{equation}
The servers in $S$ are rounded up, the others are rounded down.

\begin{lemma}\label{lem:disjoint}
Let $c$ be a power of two with $2c\le N$. For every sequence in which all moves have size at least $c$ there is another
one with the same loads, not more rules and the same property, in which every server takes part in at most one move of size
$c$.
\end{lemma}

\begin{proof}
Suppose that server $v$ takes part in two moves of size $c$. We write $u\to v$ for a move from $u$ to $v$. If the two
moves are $u\to v$ and $v\to w$, we replace them by one move $u\to w$ of size $c$, or by nothing if $u=w$. If they are
$v\to u$ and $v\to w$, we replace them by a move $v\to u$ of size $2c$ and a move $u\to w$ of size $c$. If they are
$u\to v$ and $w\to v$, we replace them by a move $u\to v$ of size $2c$ and a move $w\to u$ of size $c$. In the last two
cases the second move is left out if $u=w$. The loads do not change, the number of moves does not grow, and the number of
moves of size $c$ becomes smaller. So after finitely many steps no such server is left.
\end{proof}

\begin{lemma}\label{lem:rounding}
Let $t=2^m\le N$. If some sequence of $n$ rules has maximum error less than $t$, then there is a sequence of at most $n$
rules with maximum error less than $t$ in which all moves have size at least $t$.
\end{lemma}

\begin{proof}
Let $c$ be the smallest size of a move, and suppose that $c<t$. By Lemma~\ref{lem:disjoint} we may assume that the moves of
size $c$ are $v_s\to w_s$ for $s=1,\dots,e$ with $2e$ different servers. We delete these moves. Then the deviations of the
$v_s$ fall by $c$, and those of the $w_s$ grow by $c$. Some servers may now be \emph{bad}, that is, have a deviation of
absolute value at least $t$. The bad servers with negative deviation are among the $v_s$, and their deviations are greater
than $-t-c$. Those with positive deviation are among the $w_s$, and their deviations are less than $t+c$. So there are at most
$e$ of each kind.

As long as there are bad servers, we add a move $v\to w$ of size $2c\le t$. It raises the deviation of $v$ by $2c$ and lowers
that of $w$ by $2c$. For $v$ we take a bad server with negative deviation, and if there is none, any server with negative
deviation. For $w$ we take a bad server with positive deviation, and if there is none, any server with positive deviation.
Such servers exist because the deviations add up to $0$. A bad server $v$ gets a deviation in $(-t+c,-t+2c]$, and a server $v$
that is not bad gets one in $(-t+2c,2c)$. A bad server $w$ gets one in $[t-2c,t-c)$, and a server $w$ that is not bad gets one
in $(-2c,t-2c)$. All these intervals are contained in $(-t,t)$. So each move repairs one bad server of each kind that is
present, no new bad servers appear, and at most $e$ moves are added. The new sequence has at most $n$ rules, its maximum error
is less than $t$, and all its moves have size at least $2c$. We repeat this until all moves have size at least $t$.
\end{proof}

\section{The cost of a rounding}\label{sec:cost}

Let $t=2^m\le N$. For a set $S\subseteq A_m$ with $|S|=F_m$ let $c_m(S)$ be the smallest number of rules of a sequence that
has the loads $t(u+\one_S)$ and in which all moves have size at least $t$. Such sequences exist, since the loads are
multiples of $t$. Let $T_m$ be the smallest number such that the first $T_m$ rules of Niagara have maximum error less than
$t$. By Lemma~\ref{lem:step}(c) all moves among these rules have size at least $t$. So the loads are multiples of $t$, and
by \eqref{eq:rounded} they are $t(u+\one_{R_m})$ for a set $R_m\subseteq A_m$ with $|R_m|=F_m$. This is the rounding that
Niagara finds.

A \emph{top set} of level $m$ is the empty set or a set $\{i:f_i\ge\theta\}$ with a real number $\theta>0$. So a top set
consists of the servers with the largest $f_i$, and all servers in it belong to $A_m$.

\begin{proposition}\label{prop:main}
Let $2^m\le N$. For every set $S\subseteq A_m$ with $|S|=F_m$ and every top set $H$ of level $m$ we have
\[
  c_m(S)-|S\cap H|\ge T_m-|R_m\cap H| .
\]
\end{proposition}

The proof is in the next section. For $H=\emptyset$ the proposition says that no rounding needs fewer rules than the one
that Niagara finds. This gives the theorem.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If $2^m>N$, then the maximum error of Niagara is at most $N<2^m$ after the first rule, and by Lemma~\ref{lem:step}(b)
it stays so. If $2^m\le N$, then by Lemma~\ref{lem:rounding} and \eqref{eq:rounded} there is a set $S\subseteq A_m$ with
$|S|=F_m$ and $c_m(S)\le n$. By Proposition~\ref{prop:main} with $H=\emptyset$ we get $T_m\le n$. After $T_m$ rules the
maximum error of Niagara is less than $2^m$, and by Lemma~\ref{lem:step}(b) it stays so.
\end{proof}

\section{The induction}\label{sec:induction}

We prove Proposition~\ref{prop:main} by induction on $m$, from $m=W$ down to $m=0$.

\subsection{The highest level}

Let $m=W$, so $t=N$. If some $p_i$ is $N$, then all $f_i$ are $0$ and $S=R_W=H=\emptyset$. One rule is enough both for $S$ and for
Niagara, and both sides are equal to $1$. Otherwise all $u_i$ are $0$, $f_i=p_i/N$ and $F_W=1$. Then $S=\{i\}$ with $p_i>0$, and
$c_W(S)=1$. After the first rule of Niagara the maximum error is less than $N$. So $T_W=1$, and $R_W$ consists of a server with
the largest $p_i$, which lies in every nonempty top set. Hence $|R_W\cap H|\ge|S\cap H|$.

\subsection{Notation for the step}

Now let $2^{m+1}\le N$, and suppose that the proposition holds for $m+1$. We put $t=2^m$ and write $u_i,f_i,F,A,T,R$ and
$c(S)$ for the objects of level $m$. The objects of level $m+1$ get a prime: $p_i=2t(u'_i+f'_i)$, and so on. Let
$S\subseteq A$ with $|S|=F$, and let $H$ be a top set of level $m$.

For a statement $X$ let $[X]=1$ if $X$ is true and $[X]=0$ otherwise. Let $B$ be the set of all $i$ with $f'_i\ge\frac12$. Then
\begin{equation}\label{eq:digits}
  u_i=2u'_i+[i\in B],\qquad f_i=2f'_i-[i\in B],\qquad F=2F'-|B| .
\end{equation}
We put $e=F'-|B|$. This number may be negative, and $F=F'+e$. From \eqref{eq:digits} we see that $A'=A\cup B$. We divide
this set into the five classes
\[
  C_1=B\cap H,\quad C_2=(B\cap A)\setminus H,\quad C_3=B\setminus A,\quad C_4=H\setminus B,\quad C_5=A\setminus(B\cup H).
\]
If $H$ is given by $\theta$, then $f'_i=\frac12(f_i+[i\in B])$ is at least $\frac12(1+\theta)$ in $C_1$, between $\frac12$
and this number in $C_2$, equal to $\frac12$ in $C_3$, at least $\frac12\theta$ and less than $\frac12$ in $C_4$, and
positive but less than $\frac12\theta$ in $C_5$. Therefore
\begin{equation}\label{eq:tops}
  C_1,\qquad C_1\cup C_2,\qquad C_1\cup C_2\cup C_3=B,\qquad C_1\cup C_2\cup C_3\cup C_4=B\cup H
\end{equation}
are top sets of level $m+1$. This is also true for $H=\emptyset$, when $C_1$ and $C_4$ are empty.

Let $k_j=|C_j|$ and $r_j=|R'\cap C_j|$ for $j=1,\dots,5$. Then $r_1+\dots+r_5=F'$. We shall compare both sides of the
proposition with the four numbers
\begin{equation}\label{eq:K}
\begin{aligned}
  K_1&=r_3+r_4+r_5-k_1-k_4,&\qquad K_2&=-r_1-e,\\
  K_3&=r_5-k_1-e,&K_4&=-(r_1+r_2+r_3)-2e .
\end{aligned}
\end{equation}

\subsection{The other roundings}

We show that
\begin{equation}\label{eq:lower}
  c(S)-|S\cap H|\ge T'+\max(K_1,K_2,K_3,K_4) .
\end{equation}
Take a sequence of $c(S)$ rules with the loads $t(u+\one_S)$ in which all moves have size at least $t$. By
Lemma~\ref{lem:disjoint} we may assume that every server takes part in at most one move of size $t$. The first rule and the
larger moves contribute multiples of $2t$ to every load. By \eqref{eq:digits} the load of server $i$ is
$t(2u'_i+[i\in B]+[i\in S])$. So the servers that take part in a move of size $t$ are exactly those that lie in one of the
sets $B$ and $S$ but not in both. The number of these moves is half the number of these servers. Because of
$|B|+|S|=|B|+F=2F'$ it is $F'-|B\cap S|$. Without these moves the load of $i$ is $2t(u'_i+1)$ if $i\in B\cap S$, it is $2tu'_i$
if $i\notin B\cup S$, and it is one of these two numbers if $i$ lies in exactly one of the two sets. So it is
$2t(u'_i+[i\in S'])$ with a set $S'$ such that
\begin{equation}\label{eq:between}
  B\cap S\subseteq S'\subseteq B\cup S .
\end{equation}
The loads add up to $N$, therefore $|S'|=F'$. Moreover $S'\subseteq A'$. All remaining moves have size at least $2t$, so
\begin{equation}\label{eq:costs}
  c(S)\ge c'(S')+F'-|B\cap S| .
\end{equation}

Let $s_j=|S\cap C_j|$ and $y_j=|S'\cap C_j|$. We have $s_3=0$, $s_1+s_2+s_4+s_5=F=F'+e$ and $y_1+\dots+y_5=F'$. From
\eqref{eq:between} we get $s_1\le y_1$, $s_2\le y_2$, $s_4\ge y_4$ and $s_5\ge y_5$, and of course $s_4\le k_4$. The
induction hypothesis for $S'$ and the four top sets \eqref{eq:tops} says that $c'(S')-T'$ is at least as large as each of
the numbers
\begin{equation}\label{eq:hyp}
\begin{gathered}
  y_1-r_1,\qquad (y_1+y_2)-(r_1+r_2)=(r_3+r_4+r_5)-(y_3+y_4+y_5),\\
  (y_1+y_2+y_3)-(r_1+r_2+r_3),\qquad (y_1+\dots+y_4)-(r_1+\dots+r_4)=r_5-y_5 .
\end{gathered}
\end{equation}
Put $K=F'-|B\cap S|-|S\cap H|=F'-(s_1+s_2)-(s_1+s_4)$. We estimate this number in three ways:
\begin{align}
  K&\ge F'-2y_1-y_2-k_4=y_3+y_4+y_5-y_1-k_4,\label{eq:Ka}\\
  K&=s_5-s_1-e\ge y_5-y_1-e,\label{eq:Kb}\\
  K&=s_2+s_4+2s_5-F'-2e\ge y_4+2y_5-F'-2e=y_5-(y_1+y_2+y_3)-2e .\label{eq:Kc}
\end{align}
By \eqref{eq:costs} the number $c(S)-|S\cap H|-T'$ is at least $\bigl(c'(S')-T'\bigr)+K$. The second number in \eqref{eq:hyp}
and \eqref{eq:Ka} add up to $r_3+r_4+r_5-y_1-k_4\ge K_1$. The first one and \eqref{eq:Kb} add up to $y_5-r_1-e\ge K_2$, the
fourth one and \eqref{eq:Kb} to $r_5-y_1-e\ge K_3$, and the third one and \eqref{eq:Kc} to $y_5-(r_1+r_2+r_3)-2e\ge K_4$. Here
we used $y_1\le k_1$ and $y_5\ge0$. This proves \eqref{eq:lower}.

\subsection{Niagara between the levels}

It remains to show that $T-|R\cap H|\le T'+\max(K_1,K_2,K_3,K_4)$. Clearly $T'\le T$. After its first $T'$ rules Niagara has
the loads $2t(u'_i+[i\in R'])$, and by \eqref{eq:digits} the deviations are
\begin{equation}\label{eq:start}
  d_i=t\bigl(f_i+[i\in B]-2[i\in R']\bigr).
\end{equation}
From now on, as long as the maximum error is at least $t$, the sizes are multiples of $t$, and $d_i/t-f_i$ remains an
integer. We call a server \emph{high} if $d_i\ge t$ and \emph{low} if $d_i\le-t$. All other servers are \emph{down}, which
means $d_i=tf_i$, or \emph{up}, which means $f_i>0$ and $d_i=t(f_i-1)$. By \eqref{eq:start} the state after $T'$ rules is as
follows. The servers of $C_1$ and $C_2$ are high with $d_i=t(f_i+1)$, but up if they are in $R'$. Those of $C_3$ are high with
$d_i=t$, but low with $d_i=-t$ if they are in $R'$. Those of $C_4$ and $C_5$ are down, but low with $d_i=t(f_i-2)$ if they
are in $R'$. All others are down. Let $h$ and $l$ be the numbers of high and low servers at this moment. Because of
$F'=|B|+e$ we have
\begin{equation}\label{eq:hl}
  h=|B|-(r_1+r_2+r_3)=r_4+r_5-e,\qquad l=r_3+r_4+r_5,\qquad l-h=r_3+e .
\end{equation}

\medskip
\emph{First phase.} As long as there are high and low servers, Niagara moves from a low server $j$ to a high server $i$.
The high servers come in decreasing order of $f_i$. Of the low servers those with $d_j=t(f_j-2)$ come first, in increasing
order of $f_j$, and those with $d_j=-t$ come last. We have $a=t(1+f_i)<2t$. If $b=t(2-f_j)$, then by
Lemma~\ref{lem:step}(a) the size is $2t$ for $f_i\ge f_j$ and $t$ for $f_i<f_j$. (If $f_i>0$, compare $a+b$ with $3t$. If
$f_i=0$, then $a=t$.) In the first case $i$ is up and $j$ is down afterwards, in the second case it is the other way round.
If $b=t$, then the size is $t$, and both servers are down afterwards. So every move repairs one high and one low server, and
the phase has $\min(h,l)$ moves.

Let $M$ be the number of servers of $H$ that are up or low at the end of this phase. We claim that
\begin{equation}\label{eq:M}
  M=\min(k_1+r_4,\;r_1+r_4+r_5) .
\end{equation}
After $T'$ rules $r_1$ servers of $H$ are up, $k_1-r_1$ are high, $r_4$ are low, and the rest is down. The high servers of $H$
come before the other high servers, and the low servers come in the order $C_5$, $C_4$, $C_3$. When two servers of $H$ meet, one
of them is up afterwards and the other one is down. When a server of $H$ meets a server outside $H$, it has the larger $f$ and
is up afterwards, unless the other one is a low server of $C_3$. In this case it is down.

Suppose first that $k_1-r_1\le r_5$. Then all high servers of $H$ meet servers of $C_5$, and the low servers of $H$ meet servers
outside $H$ or nobody. So all $k_1-r_1+r_4$ of them are up or still low, and $M=k_1+r_4$. Now let $k_1-r_1>r_5$. Then the first
$r_5$ high servers of $H$ meet servers of $C_5$ and are up. For each of the other $k_1-r_1-r_5$ high servers of $H$ exactly one
server of $H$ does not count for $M$: if the high server meets a server of $C_4$, one of the two is down, if it meets a server of
$C_3$, it is down itself, and if it meets nobody, it is still high. So $M=k_1+r_4-(k_1-r_1-r_5)$. This proves \eqref{eq:M}, and
with \eqref{eq:hl} we get $h-M=\max(r_5-k_1-e,\,-r_1-e)=\max(K_3,K_2)$.

\medskip
\emph{Second phase, first case: $l\ge h$.} Now there is no high server, and $l-h$ servers are low. As long as there is a low
server, we have $t\le b<2t$, and $0<a<t$ because the deviations add up to $0$ and no server is high. So $a=tf_i$, where $i$ has
the largest $f_i$ among the servers that are down, and the size of the move is $t$. Afterwards $i$ is up. The low server is up if
its deviation was $t(f_j-2)$, and down if it was $-t$. So after $l-h$ moves the maximum error is less than $t$ for the first time,
and $T=T'+l$. All low servers of $H$ come up in this phase. Moreover each move brings up a server that was down, and this server
belongs to $H$ as long as some server of $H$ is down. At the beginning these are $|H|-M=k_1+k_4-M$ servers. Hence
$|R\cap H|=\min(M+l-h,\,k_1+k_4)$, and $T-|R\cap H|=T'+\max(h-M,\,l-k_1-k_4)=T'+\max(K_1,K_2,K_3)$.

\medskip
\emph{Second phase, second case: $l<h$.} Now there is no low server, and $h-l$ servers are high. As long as there is a high
server, we have $t\le a<2t$ and $0<b<t$. So $b=t(1-f_j)$, where $j$ has the smallest $f_j$ among the servers that are up, and the
size of the move is $t$. Afterwards both servers are down. So after $h-l$ moves the maximum error is less than $t$ for the first
time, and $T=T'+h$. At the beginning $M$ servers of $H$ are up. No server comes up in this phase, and a server of $H$ goes down
only when no server outside $H$ is up any more. At the end $R$ is the set of the servers that are up, and $|R|=F$. Hence
$|R\cap H|=\min(M,F)$. By \eqref{eq:hl} we have $h-F=r_4+r_5-e-(F'+e)=K_4$, and so
$T-|R\cap H|=T'+\max(h-M,\,h-F)=T'+\max(K_2,K_3,K_4)$.

In both cases $T-|R\cap H|\le T'+\max(K_1,K_2,K_3,K_4)$. Together with \eqref{eq:lower} this is the statement for level $m$,
and Proposition~\ref{prop:main} is proved.\qed

\section{A second proof from the theorem on the total deviation}\label{sec:second}

In this section targets may consist of real numbers. Niagara is defined as before, but $x$ runs through all integers in
\eqref{eq:choice}. The sequences are the same as before, so the sizes of their moves are $1,2,4,\dots,2^W$.

\begin{theorem}[Sadeh, Rottenstreich and Kaplan {\cite[Theorem 1]{SRK23}}]\label{thm:total}
Let $p$ be a vector of nonnegative real numbers with sum $N$. For every $n$ the total deviation of the first $n$ rules of
Niagara is at most the total deviation of every sequence of at most $n$ rules.
\end{theorem}

If \eqref{eq:choice} leads to a size less than $1$, the algorithm has to be changed, see \cite{SRK23}. By
Lemma~\ref{lem:step}(c) this does not happen as long as the maximum error is at least $1$, and we shall look only at such
moves. The theorem was first published in \cite{SRKi}.

\begin{proof}[Second proof of Theorem~\ref{thm:main}]
Suppose that the theorem is false for $p$, $m$ and $n$. Let $t=2^m$. As before we have $t\le N$, and by
Lemma~\ref{lem:rounding} and \eqref{eq:rounded} there is a sequence of at most $n$ rules with the loads $t(u+\one_S)$, where
$S\subseteq A$ and $|S|=F$. By Lemma~\ref{lem:step}(b) the maximum error of Niagara is at least $t$ after each of its first
$n$ rules. So all these rules have sizes at least $t$, and after $n$ rules the deviations are $t(f_i+c_i)$ with integers $c_i$.
The sum of the $c_i$ is $-F$.

If $A$ is empty, then the first sequence reaches the target exactly, and by Theorem~\ref{thm:total} Niagara does the same, a
contradiction. So let $A$ be nonempty. Then $0<F<|A|$. We put $\varphi=F/|A|$, choose $\varepsilon$ with $0<\varepsilon<1$, and
compare $p=t(u+f)$ with the target $\tilde p=t(u+g)$, where $g_i=(1-\varepsilon)\varphi+\varepsilon f_i$ for $i\in A$ and $g_i=0$
for $i\notin A$. We have $0<g_i<1$ for $i\in A$, the sum of all $g_i$ is $F$, and the $g_i$ are in the same order as the $f_i$,
that is, $g_i<g_j$ if and only if $f_i<f_j$.

We claim that the first $n$ rules of Niagara are the same for $p$ and $\tilde p$, if the choices between equal deviations are
made in the same way. For the first rule this is clear. Suppose that this is true for the rules so far, fewer than $n$. Then the
deviations are $t(f_i+z_i)$ for $p$ and $t(g_i+z_i)$ for $\tilde p$ with the same integers $z_i$. Which of two deviations is
larger, whether a deviation is less than, equal to or greater than a given multiple of $t$, and whether the difference of two
deviations is at least a given multiple of $t$, all this depends only on the $z_i$, on the set $A$ and on the order of the $f_i$.
So it is the same for $p$ and for $\tilde p$. Hence the maximum error is at least $t$ for $\tilde p$ as well, and the next move
has the same two servers. Its size depends only on comparisons of $a$, $b$ and $a+b$ with multiples of $t$, because smaller powers
of two do not matter in Lemma~\ref{lem:step}(a): if one of them lies in $[\alpha,\beta]$, then so does $t$, and in the second case
$2^y\ge t$. So the size is the same, too.

So after $n$ rules of Niagara the deviations for $\tilde p$ are $t(g_i+c_i)$, while the sequence with the loads $t(u+\one_S)$ has
the deviations $t(g_i-1)$ for $i\in S$ and $tg_i$ for the other $i$. By Theorem~\ref{thm:total} for $\tilde p$ we get
$\sum_i|g_i+c_i|\le\sum_{i\in A\setminus S}g_i+\sum_{i\in S}(1-g_i)$. The $c_i$ do not depend on $\varepsilon$. If $\varepsilon$
tends to $0$, then $g_i$ tends to $\varphi$ for $i\in A$, and we get
\begin{equation}\label{eq:limit}
  \sum_{i\in A}|\varphi+c_i|+\sum_{i\notin A}|c_i|\le(|A|-F)\varphi+F(1-\varphi)=2F(1-\varphi).
\end{equation}
The numbers in this sum, without the absolute values, add up to $|A|\varphi-F=0$. So the positive ones add up to at most
$F(1-\varphi)=(|A|-F)\varphi$, and the negative ones to at least $-F(1-\varphi)$. For $i\in A$ we have $\varphi+c_i\ge\varphi$ if
$c_i\ge0$, and $\varphi+c_i\le-(1-\varphi)$ if $c_i\le-1$. Hence $A$ has at most $|A|-F$ servers of the first kind and at most $F$
of the second kind. Together these are $|A|$ servers, so equality holds everywhere: we have $c_i=0$ for the first kind, $c_i=-1$
for the second kind, and $c_i=0$ for $i\notin A$. But then all deviations $t(f_i+c_i)$ have absolute value less than $t$, a
contradiction.
\end{proof}

\section{Remarks}\label{sec:remarks}

\subsection{The factor two}\label{sec:sharp}

Let $h\ge0$, $N=2^{h+2}$, and let $p=(2^{h+1},1,\dots,1)$ with $2^{h+1}$ ones. This is the example of
\cite[Section XIII-E]{SRK22}. After the first rule of Niagara the deviations are $-2^{h+1},1,\dots,1$. So $a=1$ and
$b=2^{h+1}$, the second rule moves $2^{h+1}$ addresses, and $G_2=2^{h+1}-1$. A move of size $2^h$ gives the deviations
$-2^h,1-2^h,1,\dots,1$ instead, so $E_2\le2^h$. By Theorem~\ref{thm:main} with $m=h$ we cannot have $E_2<2^h$. Therefore
$E_2=2^h$.

\subsection{Up to three servers}\label{sec:three}

For $k\le3$ nothing is lost: among at most three numbers with sum $0$ the largest absolute value is the sum of the other ones. So
the maximum error is half of the total deviation, and Theorem~\ref{thm:total} gives $G_n=E_n$ for all $n$. With four servers
this is no longer true. For $W=4$ and $p=(8,3,3,2)$ the second rule of Niagara moves $8$ addresses, and one server gets $5$ too
many. A move of size $4$ would have led to the maximum error $4$.

\subsection{The choice of the largest size}\label{sec:choice}

A small total deviation alone does not give a small maximum error. Let $n\ge2$, $s\ge0$, $r=n2^s<N$, and let
$p=(N-r,1,\dots,1)$ with $r$ ones. After $n$ rules at most $n$ servers have a positive load. So at least $r+1-n$ deviations are
at least $1$, and the total deviation is at least $2(r+1-n)$. This value is attained if server $1$ gets the first rule and then
gives single addresses to $n-1$ other servers. The maximum error is $r+1-n$. With moves of size $2^s$ it is only $2^s$, nearly $n$
times less if $s$ is large. The single moves are what Niagara would do if $x$ were the smallest and not the largest integer that
minimizes \eqref{eq:choice}.

\subsection{Targets that are not integers}\label{sec:real}

A proportion like $2:3:5$ leads to a real target $p$. For real targets with sum $N$ and for all $m\ge0$
Theorem~\ref{thm:main} holds with the same proof, because $F$ is still an integer and only moves are used that are made while
the maximum error is at least $1$. So $E_n\ge1$ implies $G_n<2E_n$, and $E_n<1$ implies $G_n<1$.

\section{Open questions}\label{sec:open}

\subsection{The best factor for a given number of servers}\label{sec:factor}

Let $k\ge3$ and $W\ge2$. Let $p_1=N/2$, and divide the other half of the addresses as evenly as possible among the other
$k-1$ servers. The largest of their shares is $z=\lceil N/(2k-2)\rceil\le N/4$. As in Section~\ref{sec:sharp} the second
rule of Niagara moves $N/2$ addresses, which gives $G_2=N/2-z$, while a move of size $N/4$ gives $E_2=N/4$. So
\begin{equation}\label{eq:ratio}
  \frac{G_2}{E_2}=\frac{N/2-z}{N/4}=2-\frac{4z}N .
\end{equation}
For fixed $k$ this tends to $2-2/(k-1)$ if $W$ grows. We computed the largest value of $G_n/E_n$ for all targets with
$3\le k\le2^W\le32$, with $W=6$ and $3\le k\le8$, and with $W=7$ and $3\le k\le5$. It is always equal to \eqref{eq:ratio}. Is this
true in general? Then $2-2/(k-1)$ would be the best factor for $k\ge3$ servers. For $k=3$ it is, by Section~\ref{sec:three}.

\subsection{The largest overload}\label{sec:overload}

In \cite{SRK22} the authors also study the largest overload $\max_i(q_i-p_i)$ of a table. If some table with at most $n$ rules
has largest overload less than $2^m$, is this also true for the first $n$ rules of Niagara? For all targets that were just
mentioned the answer is yes. The proofs above do not apply, because a server may now get much less than its share. For
$p=(2,3,3)$, for example, the loads $(0,4,4)$ have the smallest overload that is possible with two rules.

\section{Programs}\label{sec:programs}

Two Python programs accompany this paper as ancillary files. They need no other packages, compute with integers and run for
less than a minute each. The program \file{verify.py} knows only the definitions of Section~\ref{sec:definitions}. It finds the
smallest maximum error for every $n$ by a search over all sequences with loads between $-N$ and $2N$, up to $N=32$ for $k\le3$,
$N=16$ for $k=4$ and $N=8$ for $k=5$, and by a search over all sequences without negative loads, which include all tables, for
$N\le16$ and all $k\le N$, for $N=32$ and $k\le7$, and for $N=64$ and $k\le4$. With these numbers it checks
Theorem~\ref{thm:main}, Corollary~\ref{cor:conj}, formula \eqref{eq:ratio} for the largest ratio, the statement in
Section~\ref{sec:overload} and the examples. For $N\le16$ it also writes the rules of Niagara as prefix rules and looks up all
addresses. The program \file{second\_check.py} shares no code with the first one and tests the steps of the proofs:
Lemma~\ref{lem:step}, Proposition~\ref{prop:main} for all $S$ and $H$ in small cases and for random targets, the numbers of
Section~\ref{sec:induction} for Niagara, Theorem~\ref{thm:total} in small cases, and the claim on $\tilde p$ in
Section~\ref{sec:second}. The larger cases of Section~\ref{sec:open} were computed with a faster program in C++, which is not
part of the ancillary files.

\section*{Acknowledgments}

The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full
responsibility for the contents.

\end{document}